\documentclass[12pt,a4paper]{amsart}
\usepackage[margin=25mm]{geometry}
\usepackage[T1,OT1]{fontenc}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\sep}{\operatorname{sep}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newtheorem{proposition}[theorem]{Proposition}
\title[{Root separation over $\mathbb F_q[T]$}]{Root separation for polynomials over $\mathbb F_q[T]$}
\author{}
\thanks{\usefont{T1}{lmr}{m}{n}Tomislav Pejković proposed the topic and guided the research presented in
this paper. Department of Mathematics, Faculty of Science, University of
Zagreb, Bijenička cesta 30, 10000 Zagreb, Croatia (pejkovic@math.hr).}
\date{}
\hypersetup{
  pdftitle={Root separation for polynomials over F\_q[T]},
  pdfauthor={},
  pdfsubject={Number Theory (math.NT)},
  pdfkeywords={Root separation, polynomial height, function fields of positive characteristic, Diophantine approximation}
}
\begin{document}

\begin{abstract}
We study the minimum distance between distinct roots of a separable polynomial
of degree $d\ge2$ over $\mathbb F_q[T]$, with respect to the absolute
value $|T|=q$. For reducible polynomials of height $H$, the exponent
$d-1$ in the lower bound $H^{-(d-1)}$ is best possible in every degree.
In characteristic two we construct absolutely irreducible polynomials
that attain this bound at every height $q^N$, $N\ge1$.
In odd characteristic $p$, the exponent $d-1$ is best possible for
absolutely irreducible polynomials whenever $d-1=p^a m$ with $p\nmid m$
and $m\mid p^a-1$. The separation exponents for irreducible and
absolutely irreducible polynomials coincide for every $q$ and $d$.
\end{abstract}
\maketitle

{\small\raggedright
\noindent\textbf{Use of artificial intelligence.}\enspace The research was carried out under human
direction from the choice of topic and research questions to the selection
of results for the paper. OpenAI’s \mbox{ChatGPT 6.2 Astra} developed the
constructions and proofs and drafted the manuscript. Anthropic’s \mbox{Claude Fable 5.2} reviewed the manuscript, checked examples, and suggested
improvements to the proofs and to the comparison with known results.
The human review did not include an independent check of every proof.\par}

\section{Introduction}
How close can two distinct roots of an integer polynomial of given degree
and height be? For a separable integer polynomial of degree $d$ and height $H$,
Mahler~\cite{Mahler1964} gave a lower bound of order $H^{-(d-1)}$ for
the distance between any two distinct roots. In the other direction, Bugeaud and
Dujella~\cite[Theorem~1]{BD2014} constructed, for each $d\ge4$,
reducible integer polynomials of arbitrarily large height $H$ with two
roots at distance $\ll_d H^{-(2d-1)/3}$. We refer to Bugeaud and
Mignotte~\cite{BugeaudMignotte2010} for a survey.

Here we consider polynomials with coefficients in $k[T]$, where
$k=\F_q$ is the finite field with $q$ elements. Write $p$ for the
characteristic of $k$ and put $K=k(T)$. For nonzero $a,b\in k[T]$ set
$|a/b|=q^{\deg a-\deg b}$. The completion of $K$ for this absolute value
is the field of Laurent series $K_\infty=k((T^{-1}))$. We extend this
absolute value to an algebraic closure of $K_\infty$ and write
$v=-\log_q|\cdot|$.

Throughout the paper, $F=\sum_{i=0}^d a_iX^i\in k[T][X]$ is a
primitive separable polynomial of degree $d\ge2$ in $X$, with roots
$x_1,\ldots,x_d$. Thus the coefficients $a_i$ have no common factor of
positive degree. We define its height $H(F)$ and its separation $\sep(F)$ by
\[
 \begin{aligned}
 h(F)&=\max_i\deg_T a_i, & H(F)&=q^{h(F)},\\
 \sep(F)&=\min_{i<j}|x_i-x_j|, & s(F)&=-\log_q\sep(F).
 \end{aligned}
\]
Here $h(F)$ is the logarithmic height of $F$, and $\deg 0=-\infty$.
For $u=a/b$ with coprime polynomials $a,b\in k[T]$ and $b\ne0$, put
$h(u)=\max(\deg a,\deg b)$ and $H(u)=q^{h(u)}$.

For fixed $q$ and $d$, we define the separation exponent by
\[
 E_q(d)=\limsup_{h(F)\to\infty}\frac{s(F)}{h(F)}.
\]
We write $E_{q,\mathrm{red}}(d)$, $E_{q,\mathrm{irr}}(d)$ and
$E_{q,\mathrm{abs}}(d)$ when $F$ ranges over the reducible, irreducible
and absolutely irreducible polynomials, respectively. The first two classes
are defined over $K$. We say that $F$ is absolutely irreducible
if it remains irreducible over $\bar k(T)$, where $\bar k$ is an algebraic
closure of $k$. Since $F$ is primitive, this is equivalent to
irreducibility in $\bar k[T,X]$.

The discriminant gives
\begin{equation}\label{eq:bound}
 \sep(F)\ge H(F)^{-(d-1)}.
\end{equation}
In particular, $E_q(d)\le d-1$. To compare $\sep(F)$ with the right-hand
side of~\eqref{eq:bound}, we write $\Delta(F)=(d-1)h(F)-s(F)$ for
the loss in this bound. Thus
$\sep(F)=q^{\Delta(F)}H(F)^{-(d-1)}$.
Along any sequence with $h(F)\to\infty$, the quotient $s(F)/h(F)$ tends
to $d-1$ if and only if $\Delta(F)=o(h(F))$.

\begin{theorem}\label{thm:red}
Let $n=d-1\ge1$. Over every finite field $k$ there are polynomials $F$ of
arbitrarily large logarithmic height $h$ with $\Delta(F)\ll_d\sqrt h$.
We may take $F=LG$, where $L$ is linear and $G$ is absolutely
irreducible of degree $n$. In particular,
\[
 E_{q,\mathrm{red}}(d)=E_q(d)=d-1.
\]
Every reducible $F$ of logarithmic height $h\ge n-1$ satisfies
$\Delta(F)\ge n-1$. Equality holds for infinitely many values of $h$ if and only
if $p\nmid n$ or $n$ is a power of $p$. In all other cases
$\Delta(F)\ge2(n-1)$ for all sufficiently large $h$.
\end{theorem}

For $n\ge2$, the equality $E_{q,\mathrm{red}}(n+1)=n$ also follows from
a theorem of Badziahin~\cite[Theorem~5]{Badziahin}. Given
$0<\varepsilon<1$, he proves that the product
$|\alpha-u|(H(\alpha)H(u))^{n-\varepsilon}$ can be arbitrarily small
for $u\in K$ and $\alpha\in K_\infty$ of degree $n$ over $K$.
Here $H(\alpha)$ is the height of the primitive polynomial
$P\in k[T][X]$ associated with the minimal polynomial of $\alpha$ over $K$.
To see that $\alpha$ is separable, suppose that $P_X=0$. Differentiating
$P(T,\alpha)=0$ with respect to $T$ gives $P_T(T,\alpha)=0$.
Hence $P$ divides $P_T$ in $k[T][X]$ by Gauss's lemma, and comparison
of degrees in $T$ gives $P_T=0$. Since $k$ is perfect, $P$ would be a
$p$th power. This contradicts its irreducibility. Multiplying $P$ by the
primitive linear polynomial with root $u$ gives a reducible polynomial
of height $H(\alpha)H(u)$. These heights are unbounded, since there are
only finitely many polynomials of bounded degree and height over $k[T]$.
Letting $\varepsilon$ tend to zero gives the required equality.

The proof of Theorem~\ref{thm:red} gives explicit bounds for
$\Delta(F)$. For $p\nmid n$ we use an example of
Osgood~\cite{Osgood1975,Bugeaud2022}. For $n$ a power of $p$ we use a
lacunary power series as in Mahler's construction~\cite{Mahler1949}. In both
cases the factor of degree $n$ is fixed. In the construction for the
remaining degrees both factors vary.

When can $\Delta$ stay bounded as the height tends to infinity?
For reducible polynomials of degree $n+1$, this happens precisely when
some finite group of fractional linear transformations of the projective
line over $\bar k$ has an orbit of size $n$. In those degrees the factor
of degree $n$ can be kept fixed. In every other degree all reducible
polynomials of sufficiently large logarithmic height satisfy
$\Delta\gg_n\sqrt h$, and the construction of Theorem~\ref{thm:red}
shows that this order is best possible. Theorem~\ref{thm:loss} gives the
list of degrees. For example, when $d=29$ and $p=7$,
every reducible $F$ of sufficiently large height satisfies
$28h-s(F)\gg\sqrt h$, and there are polynomials of arbitrarily large
height for which $28h-s(F)\ll\sqrt h$.

\begin{theorem}\label{thm:abs}
Let $d\ge2$. In characteristic two, for every integer $N\ge1$ there is
an absolutely irreducible polynomial of degree $d$ and height $q^N$ for
which equality holds in~\eqref{eq:bound}. For $d\ge3$ the polynomial
can be chosen monic in $X$. In particular, $E_{q,\mathrm{abs}}(d)=d-1$.

In odd characteristic write $d-1=p^a m$ with $a\ge0$ and $p\nmid m$. If
$m\mid p^a-1$, there are absolutely irreducible polynomials $F$ of
degree $d$ and arbitrarily large logarithmic height $h$ satisfying
$\Delta(F)\ll_d\sqrt h$. Hence $E_{q,\mathrm{abs}}(d)=d-1$ in this
case as well.
\end{theorem}

If $p\nmid d-1$, then $a=0$ and the condition $m\mid p^a-1$ always
holds. If $d$ is also odd, Section~\ref{subsec:odddegrees} gives the
stronger estimate $\Delta(F)=O_d(1)$ along a sequence of unbounded heights.
For an example with $p\mid d-1$, take $d=11$ and $p=5$.
The construction in odd characteristic uses the identity
$|x^{p^j}-y^{p^j}|=|x-y|^{p^j}$. Starting with two conjugate roots
near a critical point, we take their $p^j$th powers and make a linear
change of variable. We estimate the height of the resulting polynomial. By~\eqref{eq:bound}, the minimal polynomial of either transformed root over $\bar k(T)$ must then have degree $d$.

For every $q$ and $d$, Section~\ref{sec:uniform} gives
$E_{q,\mathrm{abs}}(d)\ge d-8$. We obtain the stronger lower bound
$d-4$ if $p\ne3$ and $d-2$ if $d$ is odd or divisible by four.
In Section~\ref{sec:constants} we fix a divisor $c>1$ of $d$ and
consider irreducible polynomials for which $K(x)$, with $x$ a root,
has constant field $\F_{q^c}$. For this class the exponent is
$2d/c^2$. It follows that
$E_{q,\mathrm{irr}}(d)=E_{q,\mathrm{abs}}(d)$ for all $q$ and $d$.

\section{Reducible polynomials}\label{sec:reducible}
\subsection{Estimates from the discriminant and the resultant}
The Gauss norm of a polynomial over a non-Archimedean valued field is
the maximum of the absolute values of its coefficients. It is
multiplicative. Indeed, after dividing each factor by a coefficient of
maximal absolute value, both factors have nonzero reduction modulo the
maximal ideal, and so does their product. In particular,
$h(AB)=h(A)+h(B)$. For $F=a_d\prod_i(X-x_i)$, put
$M_i=\max(1,|x_i|)$. Then $H(F)=|a_d|\prod_i M_i$.
Choose two roots at distance $\sep(F)$. For every other pair use
$|x_i-x_j|\le M_iM_j$ in the formula for the discriminant. Since
$\Disc F$ is a nonzero polynomial in $T$, we obtain
\[
 \sep(F)\ge |\Disc F|^{1/2} H(F)^{-(d-1)}\ge H(F)^{-(d-1)}.
\]
For irreducible polynomials see also Ooto~\cite[Lemma~3.3]{Ooto2017}.
Applying the same argument to the resultant of two coprime polynomials
$A,B$ of degrees $i,j$, respectively, gives
\begin{equation}\label{eq:res}
 v(x-y)\le jh(A)+ih(B)-\deg_T\Res_X(A,B)
\end{equation}
for every root $x$ of $A$ and every root $y$ of $B$.

\subsection{A lower bound for \texorpdfstring{$\Delta$}{Delta} and examples of equality}
Let $W$ be reducible of degree $n+1$. For $n=1$,
\eqref{eq:bound} gives $\Delta(W)\ge0$. Suppose that $n\ge2$.
If $s(W)\le(n-1)h(W)$, then $\Delta(W)\ge h(W)$. Otherwise, two
roots at distance $\sep(W)$ must belong to different irreducible
factors by~\eqref{eq:bound}. If both factors had degree at most $n-1$,
\eqref{eq:res} would give $s(W)\le(n-1)h(W)$. Thus one factor has
degree $n$ and the other is linear. Applying~\eqref{eq:res} to them gives
\begin{equation}\label{eq:lossres}
 W(X)=F(X)(bX-a),\qquad
 \Delta(W)\ge(n-1)h(F)+\deg_T\Res_X(F,bX-a),
\end{equation}
where $F$ is irreducible of degree $n$ and $a,b\in k[T]$ are coprime.
If $h(F)=0$, each root of $F$ is a constant outside $k$. Its
distance from $a/b$ is at least one, since $a/b$ has residue in $k$
whenever $|a/b|\le1$. This contradicts $s(W)>(n-1)h(W)$, so
$h(F)\ge1$. We conclude that $\Delta(W)\ge n-1$ whenever $h(W)\ge n-1$.

Suppose first that $p\nmid n$. Let $r$ run through the powers of $p$
congruent to $1$ modulo $n$, and put $j=(r-1)/n$. Take
$F=TX^n-(T+1)$ and $u=T^j/(T+1)^j$. Then $(T+1)^{nj}F(u)=-1$, so
$v(F(u)/T)=r$. The reduction of $F/T$ modulo $T^{-1}$ is $X^n-1$,
which has $n$ simple roots. Since $u$ reduces to $1$, exactly one root
$x$ of $F$ satisfies $v(x-u)>0$, and for this root $v(x-u)=r$.
The product $F(X)((T+1)^jX-T^j)$ therefore has logarithmic height
$j+1$ and $\Delta=n-1$. Eisenstein's criterion at $T+1$ shows that $F$
is absolutely irreducible.

Next suppose that $n=P=p^e$ with $e\ge1$, and take $F=X^P+TX-1$.
It is separable since $F_X=T$. As a polynomial in $T$ it is linear
with coprime coefficients $X$ and $X^P-1$, so it is absolutely
irreducible. Put $B_j=(P^j-1)/(P-1)$ and
\[
 \alpha=\sum_{i\ge1}(-1)^{i-1}T^{-B_i},\qquad
 u_j=\sum_{i=1}^j(-1)^{i-1}T^{-B_i}.
\]
The recurrence $B_{i+1}=PB_i+1$ gives $T\alpha=1-\alpha^P$, so
$F(\alpha)=0$. Moreover, $h(u_j)=B_j$ and $v(\alpha-u_j)=PB_j+1$.
The difference $z$ between any two distinct roots of $F$ satisfies
$z^{P-1}=-T$, whence $|z|>1$. Thus the product
$W_j=F(X)T^{B_j}(X-u_j)$ has logarithmic height $B_j+1$ and satisfies
$s(W_j)=PB_j+1$. It follows that $\Delta(W_j)=P-1$.

\subsection{A construction for the remaining degrees}\label{subsec:mixed}
Suppose that $n=mP$, where $P>1$ is a power of $p$, $m>1$ and $p\nmid m$.
We construct a polynomial $Q(Z,X)$ of degree $n$ in $X$ and a
polynomial $V(Z)$ such that $Q(Z,V(Z))$ has a zero of high order at $Z=1$.
Take arbitrarily large powers $R=P^t>n$ with $R\equiv1\pmod m$.
Put $M=(R-1)/m$ and
\[
 V(Z)=\sum_{i=0}^{t-1} Z^{MP^i}.
\]
Then $V^P-V+Z^M=Z^{MR}$. Raising both sides to the $m$th power and
multiplying by $Z^R$ gives
\[
 Q(Z,X)=Z^R(X^P-X+Z^M)^m-1,\qquad
 Q(Z,V(Z))=Z^{R^2}-1=(Z-1)^{R^2}.
\]
Write $D=\deg_Z Q=2R-1$ and $E=\deg V=MR/P$. As a polynomial in
$X$, $Q$ has leading coefficient $Z^R$ and constant term $Z^{2R-1}-1$,
so it is primitive. The polynomial $Q(1,X)=(X^P-X+1)^m-1$ has $n$
simple roots, one of which is $V(1)$. By Hensel's lemma there is a
unique root $x$ of $Q$ in $\bar k[[Z-1]]$ with $x(1)=V(1)$. The
factorization of $Q(Z,V(Z))$ shows that $x-V$ has a zero of order
$R^2$ at $Z=1$, since the leading coefficient of $Q$ and the other
factors are units there.

We now prove that $Q$ is absolutely irreducible. Since $V(1)$ is a
simple root of $Q(1,X)$, exactly one irreducible factor $C$ of $Q$ over
$\bar k[Z,X]$ vanishes at $(1,V(1))$, and it occurs only once.
It follows that $C(Z,V(Z))$ is divisible by $(Z-1)^{R^2}$. Now
$R+nE=R^2$ and $E=(R-1)R/n>R-1$, so
\[
 D+(n-1)E=R^2+R-1-E<R^2 .
\]
Since $\deg_Z C(Z,V(Z))\le D+E\deg_X C$, we must have $\deg_X C=n$.
Primitivity now gives the desired irreducibility.

In the product $Q(Z,X)(X-V(Z))$ substitute $Z=1+T^{-1}$ and multiply
by $T^{D+E}$ to clear denominators. Denote the resulting polynomial by
$W$. Its coefficients have no common zero in $\bar k$. Indeed, any
common zero $T_0\ne0$ would give a common zero $1+T_0^{-1}$ of the
coefficients of the original product, which is primitive. At $T=0$,
$W$ is the nonzero coefficient of $Z^{D+E}$ in that product.
Thus $W$ is primitive. Its logarithmic height is $D+E$ because
$Q(1,X)(X-V(1))\ne0$. The roots of $Q$ have distinct residues at
$Z=1$, and exactly one agrees with $V$ to order $R^2$. Hence
\[
 s(W)=R^2,\qquad \Delta(W)=n(D+E)-R^2=(2n-1)R-n .
\]
In particular, $h(W)\ge R^2/n$ and $\Delta(W)\ll_d\sqrt{h(W)}$.

\subsection{A necessary condition for equality}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:red}]
Suppose that $p\mid n$, that $n$ is not a power of $p$, and that
$\Delta(W)<2(n-1)$ for a sequence of reducible polynomials $W$ of degree $n+1$ with $h(W)\to\infty$.
For all sufficiently large $h(W)$, \eqref{eq:lossres} gives
$W=F(X)(bX-a)$ with $h(F)=1$ and $\deg_T\Res_X(F,bX-a)<n-1$.
As $k$ is finite, only finitely many polynomials $F$ can occur. Passing
to a subsequence, we may therefore assume that $F$ is fixed. The reduced
fractions $a/b$ take infinitely many values, whereas the nonzero resultants
$S_{a,b}(T)=\Res_X(F,bX-a)$ range over a finite set.

Write $F(T,X)=C(X)T+D(X)$ with $C,D$ coprime, and put $f=-D/C$.
Then $f$ is a separable rational function of degree $n$. We shall show
that the cross-ratio of any four distinct roots of $f(X)=T$ belongs to
$\bar k$. For each of the fractions $a/b$ consider the rational function
\[
 g_{a,b}(X)=b(f(X))X-a(f(X)).
\]
It is nonzero, since $X=a(f(X))/b(f(X))$ would imply $\deg f=1$.
Every finite pole of $g_{a,b}$ is a pole of $f$. If $x$ is a finite
zero of $g_{a,b}$ and $f(x)$ is finite, then $x$ is a common root of
$F(f(x),Y)$ and $b(f(x))Y-a(f(x))$. Hence $S_{a,b}(f(x))=0$.
There are only finitely many such values $f(x)$, and each has only
finitely many preimages. Thus the numerators and denominators of all
the $g_{a,b}$ have their irreducible factors in a fixed finite set.

Fix a power $R=p^j$. There are only finitely many ways to choose,
modulo $R$, the exponents of these irreducible factors in $g_{a,b}$.
Since every constant in $k$ has an $R$th root in $k$, there are two
distinct fractions $a/b,c/d_0$ for which $g_{a,b}/g_{c,d_0}$ is an
$R$th power in $k(X)$. Evaluating at each root $x_i$ of $f(X)=T$, we find that
\[
 \frac{b(T)x_i-a(T)}{d_0(T)x_i-c(T)}
\]
is an $R$th power in the splitting field $L$ of $F$. Fractional linear
transformations preserve cross-ratios. Thus the cross-ratio of any four
distinct roots of $F$ belongs to $L^R$ for every $R=p^j$.
If $z\in L$ is transcendental over $k$, then $[L:k(z)]$ is finite.
If also $z=u^R$ for some $u\in L$, then $[k(u):k(z)]=R$, so
$R\le[L:k(z)]$. Consequently every cross-ratio belongs to $\bar k$.
By Lemma~\ref{lem:pure}, applied over $\bar k$, $n$ must be a power
of $p$, a contradiction.
\end{proof}

For a related criterion in the rational approximation of algebraic
Laurent series, see Voloch~\cite{Voloch}. Lasjaunias and de
Mathan~\cite[Lemma~3.2]{LdM} give a proof of Voloch's lemma.

\begin{lemma}\label{lem:pure}
Let $k_0$ be an algebraically closed field of characteristic $p$ and let
$f\in k_0(X)$ be a separable rational function of degree $n$ divisible
by $p$. If the cross-ratio of any four distinct roots of $f(X)=T$
belongs to $k_0$, then $n$ is a power of $p$.
\end{lemma}
\begin{proof}
Write $n=mP$, where $P$ is the largest power of $p$ dividing $n$,
and suppose that $m>1$. Then $n\ge6$. Let $v_0$ be a valuation of
the splitting field of $f(X)=T$ that is trivial on $k_0$. Since $k_0$
is infinite, a fractional linear transformation over $k_0$ makes the
reductions of all the roots finite. If $x_1,x_2$ have the same reduction
and $x_3,x_4$ both reduce to other points, then
\[
 v_0\!\left(\frac{(x_1-x_2)(x_3-x_4)}{(x_1-x_3)(x_2-x_4)}\right)>0.
\]
Indeed, the numerator vanishes upon reduction and the denominator is a
unit. This is impossible because the cross-ratio is a nonzero constant.
Thus, if two roots have the same reduction, at least $n-1$ roots have
that reduction. Since fractional linear transformations preserve
cross-ratios, this conclusion also holds after a change of coordinates
over an extension field.

We apply this observation to the fibers of $f$. Factor the homogeneous
equation of a fiber into linear forms and normalize each form to have
Gauss norm one. The scalar multiplying their product is a unit, since
the homogeneous numerator and denominator of $f$ have no common zero.
Reduction therefore gives the roots of the specialized equation with
their multiplicities. Hence each ramified fiber consists either of a
single point of multiplicity $n$ or of two points of multiplicities $n-1$ and $1$.

We claim that $f$ is totally ramified at some point. Otherwise every
ramification index greater than one would equal $n-1$, which is prime
to $p$. Write $f=A/B$ in lowest terms and homogenize $A'B-AB'$ to
degree $2n-2$. The zeros of this form are the critical points of $f$.
At a point of ramification index $e$ prime to $p$, differentiation in
local coordinates shows that the form vanishes to order $e-1$. Thus
every zero would have multiplicity $n-2$, forcing $n-2$ to divide
$2n-2$. This is impossible for $n\ge6$.

Choose coordinates on the source and target so that a totally ramified
point and its image are both zero. The numerator has a zero of order
$n$ at $0$, so $f(X)=aX^n/B(X)$ with $aB(0)\ne0$.
Substituting $T=t^n$ and $X=tY$ gives
\[
 aY^n-B(tY)=0 .
\]
The leading coefficient is a unit at $t=0$. The reduction
$aY^n-B(0)$ has $m$ distinct roots, each of multiplicity $P$. Thus
exactly $P$ of the roots reduce to each of these points. Since
$1<P<n-1$, this contradicts the conclusion of the first paragraph.
\end{proof}

\section{Equality in characteristic two}\label{sec:two}
\begin{proof}[Proof of Theorem~\ref{thm:abs} in characteristic two]
Fix $N\ge1$. For $d=2$, take $G=T^NX^2+X+1$. Its reciprocal polynomial
$T^N+X^2+X$, regarded as a polynomial in $T$ over $\bar k[X]$, is
irreducible by Eisenstein's criterion at $X$. Thus $G$ is absolutely
irreducible, and its two roots differ by $T^{-N}$.

For $d\ge3$, we construct a monic polynomial $F$ whose reciprocal
attains equality in~\eqref{eq:bound}. Write $\ell=d-2$, let $e$ be the
least even integer greater than or equal to $\ell$, and put
\[
 A=(X+1)^{e-\ell},\qquad B=\frac{X^e+X}{A},\qquad
 F=B(X)(X^2+T^N)+A(X).
\]
Since $X^e+X$ has derivative one and vanishes at both $0$ and $1$,
the polynomials $A$ and $B$ are coprime. The polynomial $B$ is monic
and squarefree of degree $\ell$, with $B(0)=0$ and $A(0)=1$.
Thus $F$ and $G=X^dF(1/X)$ are both monic of degree $d$ and logarithmic
height $N$. As a polynomial in $Z$ over $\bar k[X]$, $(BX^2+A)Z^N+B$
is primitive and satisfies Eisenstein's criterion at $X$. Substituting
$Z=1/T$ and clearing denominators gives $F$, so $F$ and $G$ are both
absolutely irreducible.

Reducing $T^{-N}F$ modulo $T^{-1}$ gives $B$. By Hensel's lemma,
each of the $\ell$ simple roots of $B$ lifts to a unique root of $F$ of
absolute value at most one. Every such root reduces to a root of $B$.
The remaining two roots $x_1,x_2$ satisfy $|x_i|>1$ and
$x_i^2+T^N=A(x_i)/B(x_i)$. Since $A$ and $B$ are monic and
$\deg A\le\deg B$, the right-hand side has absolute value at most one.
Hence $|x_1|=|x_2|=R$, where $R=q^{N/2}$.

In characteristic two we have $BF'-B'F=(AB)'=1$, so $F$ is separable
and $|F'(x_1)|=|B(x_1)|^{-1}=R^{-\ell}$. Each of the $\ell$ roots
of absolute value at most one is at distance $R$ from $x_1$. Since $F$
is monic, the identity $F'(x_1)=\prod_{x\ne x_1}(x_1-x)$ gives
$R^\ell|x_1-x_2|=R^{-\ell}$. The distance between the corresponding
roots of $G$ is therefore $R^{-2\ell-2}=q^{-(d-1)N}$, as required.
\end{proof}

\section{Absolutely irreducible polynomials in odd characteristic}\label{sec:odd}
In odd characteristic we can strengthen~\eqref{eq:bound} for
absolutely irreducible polynomials of logarithmic height at least two.

\begin{proposition}\label{prop:oddheight}
Let $F$ be a separable absolutely irreducible polynomial of degree $d\ge2$
and logarithmic height $h\ge2$. If $p$ is odd, then
\[
 s(F)\le(d-1)(h-1)+\tfrac12,
 \qquad\text{or equivalently}\qquad \Delta(F)\ge d-\tfrac32.
\]
\end{proposition}
\begin{proof}
Put $t=1/T$. Choose $a\in\bar k$ different from the residue of every
root $x_i$ of $F$ for which $|x_i|\le1$. Then
$|x_i-a|=M_i=\max(1,|x_i|)$ for every $i$. The roots
$y_i=1/(x_i-a)$ of the polynomial
\[
 G(t,Y)=t^hY^dF(1/t,a+1/Y)
\]
all have absolute value at most one. Moreover, $\deg_t G\le h$, and its
leading coefficient as a polynomial in $Y$ is nonzero at $t=0$ because
$|F(T,a)|=H(F)$. Substituting $|y_i-y_j|=|x_i-x_j|/(M_iM_j)$ in
the formula for the discriminant gives
\[
 \sum_{i<j}v(y_i-y_j)=(d-1)h-\tfrac12\deg_T\Disc F\le(d-1)h.
\]

Let $m=(d-1)(h-1)+1$ and suppose that $s(F)>m-\tfrac12$.
As $h\ge2$, we have $2s(F)>(d-1)h$. At least one pair satisfies
$v(y_i-y_j)\ge s(F)$, since $M_iM_j\ge1$. All terms in the sum
above are nonnegative, so there is exactly one such pair, say
$y_1,y_2$. Every automorphism of the splitting field of $G$ over
$\bar k((t))$ preserves the set $\{y_1,y_2\}$. Hence
$b=(y_1+y_2)/2$ belongs to $\bar k[[t]]$ and
$(y_1-y_2)^2$ belongs to $\bar k((t))$. In particular
$2v(y_1-y_2)$ is an integer greater than $2m-1$. It follows that
$v(y_i-b)\ge m$ for $i=1,2$.

We now choose a nonzero polynomial $Q\in\bar k[t,Y]$ of degree at most
$h-1$ in $t$ and at most $d-1$ in $Y$. The condition
$Q(t,b)\equiv0\pmod{t^m}$ gives at most $m$ homogeneous linear equations
in the $hd$ coefficients of $Q$. Choose $h+d-3$ distinct nonzero elements
$c\in\bar k$ at which the leading coefficient of $G$ in $Y$ does not
vanish. For each $c$, choose a root $z$ of $G(c,Y)$ and impose the
additional equation $Q(c,z)=0$. Since $m+h+d-3=hd-1$, the system
has a nonzero solution.

The resultant $D(t)=\Res_Y(G,Q)$ is nonzero since $G$ is irreducible
over $\bar k(t)$ and $\deg_Y Q<d$. Its degree is at most
$d(h-1)+(d-1)h$. On the other hand, $v(Q(t,y_i))\ge m$ for $i=1,2$,
since $v(y_i-b)\ge m$ and $Q(t,b)\equiv0\pmod{t^m}$. The product
formula for the resultant now gives a zero of order at least $2m$ at
$t=0$. Also $D(c)=0$ at each of the $h+d-3$ points chosen above. Thus
\[
 \deg D\ge 2m+h+d-3=d(h-1)+(d-1)h+1,
\]
a contradiction.
\end{proof}

For every $d\ge3$, equality in Proposition~\ref{prop:oddheight} is
attained at $h=2$ by a polynomial monic in $X$. To see this, put
\[
 g_0(z)=1+z,\qquad g_{i+1}(z)=1+\frac{z^2}{g_i(z)},\qquad
 T=z^{-2}+g_{d-3}(z),\qquad y=z^2 .
\]
Write $g_i=A_i/B_i$ in lowest terms. The recursion replaces
$(A_i,B_i)$ by $(A_i+z^2B_i,A_i)$. The two polynomials remain coprime,
have constant term one and have degrees $i+1,i$ at step $i$.
Write $T=P(z)/Q(z)$ in lowest terms. Since $\deg P=d$ and
$\deg Q=d-1$, the equation $P(z)-TQ(z)=0$ shows that $z$ is integral
over $k[T]$. Moreover,
$g_0(z)-g_0(-z)=2z$, and each step multiplies this difference by
$-z^2/(g_i(z)g_i(-z))$. Hence, for $g=g_{d-3}$,
\[
 \operatorname{ord}_{z=0}\bigl(g(z)-g(-z)\bigr)=2d-5 .
\]
In particular $T(z)\ne T(-z)$, so $k(T,y)=k(z)$, also after extending
the constants to $\bar k$. The monic minimal polynomial of $y$ over
$k(T)$ therefore belongs to $k[T][X]$, is absolutely irreducible and
has degree $d$ in $X$. Its degree in $T$ is $[k(z):k(z^2)]=2$.
It is separable since the pole of $T$ at zero has order two.

Put $w=T^{-1/2}$. Substituting $z=wZ$ gives
$Z^2=1+w^2Z^2g(wZ)$. Its roots $1,-1$ modulo $w$ are simple and lift
to roots $Z_+,Z_-\in\bar k[[w]]$. Put $z_\pm=wZ_\pm$. Since $g$ is
regular at zero, $v(g(z_-)-g(-z_+))\ge v(z_-+z_+)$. On the other hand,
\[
 v\bigl(g(z_+)-g(z_-)\bigr)
 =v\!\left(\frac{z_+^2-z_-^2}{z_+^2z_-^2}\right)
 =v(z_++z_-)-\tfrac32 .
\]
The last quantity is therefore also $v(g(z_+)-g(-z_+))=(2d-5)/2$.
It follows that $v(z_+^2-z_-^2)=d-\tfrac12$, as required.

For quadratics equality holds at every logarithmic height $h\ge2$, and
for cubics it holds at arbitrarily large heights. For the quadratic example, let $h\ge1$ and take
$\delta\in\{0,1\}$ with $\delta\equiv h\pmod2$. The polynomial
\[
 (T^h-T^{1-\delta})X^2-2T^{(h+\delta)/2}X+T^\delta
\]
is primitive. Its discriminant $4T$ is not a square in $\bar k(T)$, so
the polynomial is absolutely irreducible. Since its leading coefficient
has degree $h$, the quadratic formula gives $s=h-\tfrac12$. This also
proves Theorem~\ref{thm:abs} for $d=2$.

For the cubic example we use the continued fraction of a root, as in
Sch\"onhage's construction over the integers
(see Bugeaud and Mignotte~\cite[Section~6]{BugeaudMignotte2010}).
As a polynomial in $T$, the cubic $X^3+TX-1$ is linear with relatively
prime coefficients $X$ and $X^3-1$, so it is absolutely irreducible. With $t=1/T$, Hensel's lemma
applied to $tX^3+X-t$ gives a root $\alpha\in K_\infty$ with
$|\alpha|=q^{-1}$. The other two roots $\beta,\gamma$ of the cubic satisfy
$\beta+\gamma=-\alpha$ and $\beta\gamma=T+\alpha^2$.
It follows that $|\beta|=|\gamma|=q^{1/2}$ and, since $p\ne2$,
that $|\beta-\gamma|=q^{1/2}$.

Let $A'/B'$ and $A/B$ be two consecutive convergents of the continued
fraction of $\alpha$, with $n=\deg B\ge1$. By
Ooto~\cite[Lemma~4.1]{Ooto2017}, $AB'-A'B\in k^\times$,
$|B\alpha-A|<q^{-n}$ and $|B'\alpha-A'|=q^{-n}$. Since the determinant
is a unit, the substitution $y=(B'x-A')/(Bx-A)$ preserves primitivity
and absolute irreducibility. Up to a factor in $k^\times$, the
resulting cubic is the product of the three linear factors $(Bx-A)Y-(B'x-A')$ for
$x=\alpha,\beta,\gamma$. Their Gauss norms are $q^{-n}$,
$q^{n+1/2}$ and $q^{n+1/2}$, respectively. The cubic therefore has
logarithmic height $n+1$, and the distance between the images of $\beta$
and $\gamma$ is
\[
 \frac{|\beta-\gamma|}{|B\beta-A|\,|B\gamma-A|}=q^{-2n-1/2}.
\]
Proposition~\ref{prop:oddheight} now gives $s=2n+\tfrac12$ and
$\Delta=\tfrac32$. Since $\alpha$ is irrational, the degrees of the
denominators of its convergents tend to infinity.

We shall approximate an element of a quadratic extension
of $k(T)$ by rational functions in $k(T)$. We use the following elementary
observation. If an involution interchanges $z$ and $z'$ and sends $w$ to
$1/w$, then it fixes
\[
 y=\frac{zw+z'}{w+1}.
\]
When $z\ne z'$, we can solve for $w$ to obtain $w=(z'-y)/(y-z)$.

\begin{lemma}\label{lem:quadraticapprox}
Let $k$ be a field of odd characteristic $p$, let $\sigma$ be an indeterminate
and put $T=\sigma+\sigma^{-1}$. For $g\in k(\sigma)$ write
$g^*(\sigma)=g(\sigma^{-1})$, and let $\operatorname{ord}_0$ denote the
order at $\sigma=0$. Suppose that $g\ne g^*$. For every power $r$ of $p$,
the rational function
\[
 B_r(g)=\frac{g-\sigma^r g^*}{1-\sigma^r}
\]
belongs to $k(T)$ and satisfies
\[
 h(B_r(g))\le r/2+O_g(1),\qquad
 \operatorname{ord}_0(B_r(g)-g)=r+\operatorname{ord}_0(g-g^*).
\]
For all sufficiently large powers $r$ of $p$, there is also a rational
function $V_r\in k(T)$ with a simple pole at $T=2$ such that
\[
 h(V_r)\le r/2+O_g(1),\qquad \operatorname{ord}_0(V_r-g)=r+O_g(1).
\]
\end{lemma}
\begin{proof}
Take $z=g^*$, $z'=g$ and $w=-\sigma^r$ in the observation above.
Then $B_r(g)$ is fixed by $\sigma\mapsto\sigma^{-1}$ and hence belongs to $k(T)$.
Clearing the denominators of $g$ and $g^*$ shows that $B_r(g)$ has
degree at most $r+O_g(1)$ in $\sigma$. Its degree in $\sigma$ is twice its
height as a rational function of $T$, since $T$ has degree two in $\sigma$.
The formula for the order at zero follows from
$B_r(g)-g=\sigma^r(g-g^*)/(1-\sigma^r)$.

To obtain the pole at $T=2$, put $G=1/(T-2)$, $w=1/(g-G)$ and
$V_r=G+1/B_r(w)$. We have $w\ne w^*$ and
$h(V_r)\le h(G)+h(B_r(w))\le r/2+O_g(1)$. For large $r$,
$B_r(w)$ and $w$ have the same order at zero. Thus
$V_r-g=(w-B_r(w))/(wB_r(w))$ has order $r+O_g(1)$ at zero.
At $\sigma=1$ the denominator of $B_r(w)$ is $(1-\sigma)^r$.
For large $r$ the order of its numerator
$w-w^*+(1-\sigma)^rw^*$ equals that of $w-w^*$.
Hence $1/B_r(w)$ vanishes at $T=2$, and $V_r$ has a simple pole there.
\end{proof}

Suppose now that $p$ is odd. Put $n=d-1$ and let $P$ be the largest power of $p$ dividing $n$. Thus $P=1$ when $p\nmid n$. Write $n=mP$ and suppose that $n\ge2$ and $m\mid P-1$.
The proof starts with a polynomial of degree $n+1$ whose reduction
has precisely one double root. The two roots reducing to it are
conjugate over the Laurent series field $\bar k((\sigma))$. We use their $R$th powers,
where $R$ is a power of $p$, to construct a polynomial over $k(T)$.
The distance between the resulting roots will rule out every proper
factor containing them.

\begin{proof}[Proof of Theorem~\ref{thm:abs} in odd characteristic]
Put $L(X)=X$ if $P=1$ and $L(X)=X^P-X$ otherwise. Its derivative
$\epsilon=L'$ is $1$ or $-1$, respectively. The polynomial $L$ is
additive and satisfies
\[
 L(bY)=bD_{b^m}(Y),\qquad
 D_U(Y)=
 \begin{cases}Y,&P=1,\\ U^{(P-1)/m}Y^P-Y,&P>1.\end{cases}
\]
For $P>1$ the exponent of $U$ is an integer by hypothesis.

\emph{A critical point of a rational function.}
Put $u=L(x)$ and consider the rational function of degree $n+1$
\[
 f(x)=x+\frac{au}{u^m-1}.
\]
We choose $a$ so that we can describe a zero of $f'$ explicitly.
If $w=u^m-1\ne0$, the equation $f'(x)=0$ becomes
$w^2=\epsilon a\{m+(m-1)w\}$. Completing the square gives
\[
 \left(\frac{2m}{w}+m-1\right)^2=(m-1)^2+\frac{4m\epsilon}{a}.
\]
In the notation of Lemma~\ref{lem:quadraticapprox}, let
$z=\sigma-\sigma^{-1}$. Since $z^*=-z$ and $z^2=T^2-4$, we may take
\[
 a=\frac{4m\epsilon}{z^2-(m-1)^2}\in k(T),\qquad
 w=\frac{2m}{z-(m-1)}.
\]
At $\sigma=0$ we have $v(\sigma)=1$, since $1/T=\sigma/(1+\sigma^2)$.
In particular $v(w)=1$. Modulo $\sigma$, the equation
$L(x)^m=1+w$ has only simple roots. By Hensel's lemma it has a
root $x_*$ in $\mathcal O=\bar k[[\sigma]]$. Put $t_*=f(x_*)$. Then
\[
 J=L(t_*)^m=(1+w)\{1+D_{1+w}(a/w)\}^m\in k(\sigma).
\]
Since $\epsilon a/w=w/(m+(m-1)w)$, the expansion at $w=0$ gives
$D_{1+w}(a/w)=w/m+O(w^2)$ and hence $J=1+2w+O(w^2)$.
Under $\sigma\mapsto\sigma^{-1}$, the function $w$ becomes
$-mw/(m+(m-1)w)=-w+O(w^2)$. It follows that $v(J-J^*)=1$.

\emph{Two conjugate roots.}
For $P>1$ take $R=P^j$ and let $j$ tend to infinity. For $P=1$ let $R$
run through the powers of $p$ congruent to one modulo $m$. Put $\beta=B_R(J)$.
Lemma~\ref{lem:quadraticapprox} gives
\[
 h(\beta)\le R/2+O_n(1),\qquad v(\beta-J)=R+1.
\]
Write $L^m(X)=L(X)^m$. Since $(L^m)'(t_*)$ is a unit,
Hensel's lemma gives $t\in\mathcal O$ with $L(t)^m=\beta$ and
$v(t-t_*)=R+1$. On clearing denominators in $f(X)=t$, we obtain
the monic polynomial
\[
 N_t(X)=(X-t)(L(X)^m-1)+aL(X).
\]
As $v(a/w)>0$, we have $t\equiv t_*\equiv x_*\pmod{\sigma}$. Thus
$N_t$ reduces to $(X-\bar x_*)(L(X)^m-1)$, which has $n-1$ simple
roots and a double root at $\bar x_*$. The simple roots lift to
roots in $\mathcal O$. Dividing out their linear factors and substituting
$X=x_*+Z$, we obtain
\[
 N_t(x_*+Z)=U(Z)(Z^2+c_1Z+c_0),
 \qquad U\in\mathcal O[Z],\quad U(0)\in\mathcal O^\times,\quad c_0,c_1\in\mathcal O .
\]
Since $f(x_*)=t_*$ and $f'(x_*)=0$, we have $N_{t_*}(x_*)=N_{t_*}'(x_*)=0$.
It follows that
\[
 N_t(x_*)=-(t-t_*)w,\qquad
 N_t'(x_*)=-(t-t_*) (L^m)'(x_*).
\]
Evaluating the factorization and its derivative at zero gives
$v(c_0)=R+2$ and $v(c_1)\ge R+1$. Consequently
$v(c_1^2-4c_0)=R+2$. This is odd, so the quadratic factor is
irreducible over $\bar k((\sigma))$. The corresponding roots $x_1,x_2$
of $N_t$ satisfy $v(x_1-x_2)=(R+2)/2$, and all $n+1$ roots of $N_t$
are distinct.

\emph{An equation over $k(T)$.}
Put $b=L(t)$, so that $b^m=\beta$ is a unit. For each root $x$ of
$N_t$, put $Y=(x^R-t)/b$. Then $L(x^R)=b(1+D_\beta(Y))$ and
$(x-t)^R=b(Y-C)$, where $C=(t^R-t)/b$. If $P=1$, then
$C=\beta^{(R-1)/m}-1$. If $P>1$, raising $t^P-t=b$ to the powers
$1,P,\ldots,P^{j-1}$ and adding gives
$C=\sum_{i=0}^{j-1}\beta^{(P^i-1)/m}$. In either case $C$ is a polynomial
in $\beta$ of degree at most $(R/P-1)/m$.
Raise $N_t(x)=0$ to the $R$th power and divide by $b$ to obtain
\[
 (Y-C)\bigl\{\beta(1+D_\beta(Y))^m-1\bigr\}
                 +a^R(1+D_\beta(Y))=0 .
\]
This equation has degree $n+1$ over $k(T)$. Its roots are distinct
because $x\mapsto x^R$ is injective. Let $F\in k[T][Y]$ be the
primitive polynomial obtained by clearing denominators. The coefficients
on the left are polynomials in $\beta$ and $a$ of degrees at most
$P+(R/P-1)/m$ and $R$, respectively. It follows that
\[
 h(F)\le\bigl(P+(R/P-1)/m\bigr)h(\beta)+Rh(a)
       \le\frac{R^2}{2n}+O_n(R).
\]

The two roots $Y_i=(x_i^R-t)/b$, $i=1,2$, are conjugate over
$\bar k((\sigma))$. They are therefore roots of the same irreducible
factor $A$ of $F$ over $\bar k(T)$, taken primitive over $\bar k[T]$.
Since $b$ is a unit, $v(Y_1-Y_2)=R(R+2)/2$.
If $\deg_Y A\le n$, applying~\eqref{eq:bound} to $A$ gives
\[
 R(R+2)/2\le(n-1)h(A)\le(n-1)h(F)
               \le(n-1)R^2/(2n)+O_n(R),
\]
which is impossible for large $R$. Thus $F$ is absolutely irreducible.
Applying~\eqref{eq:bound} to $F$ gives $nh(F)\ge R(R+2)/2$.
Combining the two estimates for $h(F)$ gives $h(F)\asymp_n R^2$ and
$\Delta(F)\le nh(F)-R(R+2)/2\ll_n R\ll_n\sqrt{h(F)}$.
\end{proof}

\section{Lower bounds in all degrees}\label{sec:uniform}
We give a lower bound for the separation exponent in every degree.
For odd degrees we also estimate the separation at finite height.

\begin{theorem}\label{thm:universal}
For every finite field $k=\mathbb F_q$ of characteristic $p$ and every $d\ge2$,
\[
 E_{q,\mathrm{abs}}(d)\ge
 \begin{cases}
 d-2,&d\text{ odd or }4\mid d,\\
 d-4,& d\equiv2\pmod4,\ p\ne3,\\
 d-8,& d\equiv2\pmod4,\ p=3 .
 \end{cases}
\]
If $d$ and $p$ are odd, put $j=1$ when $p\nmid d-1$ and $j=2$ otherwise.
There are absolutely irreducible polynomials $F$ of degree $d$ and
arbitrarily large logarithmic height $h$ for which
$s(F)\ge(d-j)h-O_d(1)$.
\end{theorem}

Theorem~\ref{thm:abs} proves the assertion about the exponent if $p=2$
or $p\nmid d-1$. We first prove the estimate for odd $d$ and $p$.

\subsection{Odd degrees}\label{subsec:odddegrees}
Suppose that $d\ge3$ and $p$ are odd. Take $j=1$ if $p\nmid d-1$
and $j=2$ otherwise, and put $\nu=d-j$. Then $p\nmid j\nu$ and
$\gcd(d,2\nu)=1$. We shall use a rational function $f$ of degree $d$
with a simple critical point. The two roots of $f(X)=t$ near this point
will give the required estimate $s(F)\ge\nu h(F)-O_d(1)$.

Let $c=\nu/j$ in $\mathbb F_p$ and put $A=(1+c)^2$, $B=(1-c)^2$.
We choose a nonsquare $\lambda\in\mathbb F_p$ for which
$(1-\lambda)(A-B\lambda)$ is also a nonsquare.
To see that such a choice is possible, put $N=(p-1)/2$.
For every nonsquare $v$, both $1-v$ and $A-Bv$ are nonzero, since
$A$ and $B$ are squares and $A-B=4c\ne0$.
If their product were always a square, then
\[
 P(X)=(A-BX)^N-(1-X)^N
\]
would vanish at all roots of $X^N+1$. As $\deg P\le N$, it would be a
constant multiple of $X^N+1$. At least one of $A,B$ is a nonzero square,
so either the constant coefficient or the coefficient of $X^N$ in $P$
is zero. This would give $P=0$, whereas $P(1)=(4c)^N\ne0$.

Put $u=x^\nu$, $\rho(u)=(u-\lambda)/(1-u)$ and
\[
 t=f(x)=x^j\rho(u),\qquad z=t^\nu,\qquad D=\lambda^d,\qquad
 W=u+\lambda/u,\qquad U=z+D/z .
\]
The involution $u\mapsto\lambda/u$ sends $\rho$ to $\lambda/\rho$ and
$z=u^j\rho^\nu$ to $D/z$. Thus $U$ belongs to the fixed field $k(W)$.
Its degree in $W$ is $d$, since $z$ has degree $d$ in $u$ and both
$u\mapsto W$ and $z\mapsto U$ have degree two.
Away from the zeros and poles of $f$, the equation $f'(x)=0$ becomes
\[
 (u-\lambda)(1-u)+cu(1-\lambda)=0.
\]
Its discriminant is $(1-\lambda)(A-B\lambda)$, so its two roots
$u_0$ and $\lambda/u_0$ are conjugate over $\mathbb F_p$.
Neither is $0$, $1$ or $\lambda$. Write $z_0=u_0^j\rho(u_0)^\nu$.
Then $z_0^p=D/z_0$ and $U_0=z_0+D/z_0$ belongs to $\mathbb F_p$.
If $z_0^2=D$, we would have $z_0^p=z_0$, making $D$ a square in
$\mathbb F_p$. Since $d$ is odd, $D=\lambda^d$ is a nonsquare.
We therefore have $z_0^2\ne D$. Take $T=1/(U-U_0)$.

Choose $1\le b\le2\nu$ with $db\equiv1\pmod{2\nu}$, and let $r$ run
through the powers of $p$ congruent to $1$ modulo $2\nu$. Put
\[
 e=\lambda^{(r-db)/(2\nu)},\qquad w=\frac{x^r}{et^b},\qquad
 y=\frac{zw+D/z}{w+1}.
\]
Since $d\equiv j\pmod\nu$, we have
$w=e^{-1}u^{(r-jb)/\nu}\rho(u)^{-b}$.
Its product with its image under $u\mapsto\lambda/u$ is
$\lambda^{(r-db)/\nu}/e^2=1$. Thus the involution fixes $y$, and
$y\in k(W)$.

Over $\bar k(t)$ the elements $y$ and $x^r$ are related by a fractional
linear transformation. They generate $\bar k(x)$ over $\bar k(t)$,
since $\bar k(x)/\bar k(t)$ is separable and $x$ is purely inseparable
over $\bar k(t,x^r)$. Thus $y$ has degree $d$ over $\bar k(t)$ and
at least $d$ over $\bar k(T)$. As $[k(W):k(T)]=d$, we have
$k(T,y)=k(W)$, and the same equality holds over $\bar k$.
The primitive polynomial $F(T,Y)$ associated with the minimal polynomial
of $y$ is therefore absolutely irreducible. It is separable in $Y$ since both $f(x)$ and
$U=t^\nu+D/t^\nu$ have nonzero derivative. Moreover,
\[
 h(F)=\deg_T F=[k(W):k(y)]=\deg_W y .
\]
After substituting $t=f(x)$, the coefficients of the fractional linear
transformation from $x^r$ to $y$ and of its inverse have degrees in
$x$ bounded in terms of $d$. Hence $\deg_x y=r+O_d(1)$.
Since $\deg_x W=2\nu$, we obtain $h(F)=(r+O_d(1))/(2\nu)$.

Choose $x_0$ with $x_0^\nu=u_0$ and set $t_0=f(x_0)$.
The derivative of $U=t^\nu+D/t^\nu$ at $t_0$ is nonzero, since
$p\nmid\nu$ and $z_0^2\ne D$. Consequently
$v(t-t_0)=v(U-U_0)=1$ at $t=t_0$.
The simple root $u_0$ of the critical equation gives a simple zero of
$f'$ at $x_0$. Thus $f(X)-t_0=(X-x_0)^2g(X)$ with $g(x_0)\ne0$.
As $p$ is odd, $g$ has a square root in $\bar k[[X-x_0]]$.
The local parameter $(X-x_0)\sqrt{g(X)}$ takes the values
$\pm\sqrt{t-t_0}$ at the two roots reducing to $x_0$.
Their difference has valuation $1/2$.
At $t=t_0$ the fractional linear transformation from $x^r$ to $y$ has
regular coefficients and its determinant is a unit, since $t_0\ne0$
and $z_0^2\ne D$. At the common residue of the two $r$th powers,
either this transformation or its reciprocal has a unit denominator.
In that coordinate the difference of the two images has valuation $r/2$.
Replacing $F$ by its reciprocal polynomial if necessary preserves its
height and gives $s(F)\ge r/2\ge\nu h(F)-O_d(1)$.

For example, $27\le E_{7^a,\mathrm{abs}}(29)\le28$ for every $a\ge1$.
Whether $E_{7^a,\mathrm{abs}}(29)=28$ remains open.

\subsection{A construction for even degrees}
Suppose that $d=2\ell+b$, where $\ell,b\ge1$, $\gcd(\ell,b)=1$
and $p\nmid 2b\ell$. We shall construct absolutely irreducible
polynomials $F$ of degree $d$ and arbitrarily large logarithmic height
$h$ for which
\begin{equation}\label{eq:uniform-even}
 s(F)\ge 2\ell h-O_{q,d}(\sqrt h).
\end{equation}
If $p\mid d$, then $p\nmid d-1$, and Theorem~\ref{thm:abs} gives
the same estimate with $d-1$ in place of $2\ell$. Since $d-1\ge2\ell$,
we may assume that $p\nmid d$. The construction uses two properties of a rational
function $f$. Near a simple critical point of $f$, the equation $f(x)=t$
has two roots close to each other when $t$ is close to the critical
value. At $T=2$, Eisenstein's criterion will give an irreducible
equation of degree $d$.

As in Lemma~\ref{lem:quadraticapprox}, write $T=\sigma+\sigma^{-1}$.
Put
\[
 z=\frac{1+\sigma}{1-\sigma},\qquad
 a=\frac{bd}{(b-\ell)^2-z^2}.
\]
We have $z^2=(T+2)/(T-2)$, so $a\in k(T)$ has a simple zero at $T=2$.
The substitution $\sigma\mapsto\sigma^{-1}$ sends $z$ to $-z$. Set
\[
 u=x^\ell,\qquad A=u^2-2au+a,\qquad B=au^2-2au+1,\qquad
 t=f(x)=x^b A/B.
\]
The two quadratics have the same nonzero discriminant $4a(a-1)$.
They have no common zero. Indeed, $A-B=(1-a)(u^2-1)$, whereas
$A(1)$ and $A(-1)$ are both nonzero. Since $B(0)=1$, it follows that
$\deg f=d$. The identity $B(u)=u^2 A(1/u)$ explains our choice of $A$
and $B$. Write
\[
 W=u+u^{-1},\qquad \xi=t^\ell=u^b(A/B)^\ell,\qquad V=\xi+\xi^{-1}.
\]
Under $u\mapsto u^{-1}$, the function $\xi$ goes to $\xi^{-1}$,
so $V=\Phi(W)$ for some rational function $\Phi$ over $k(T)$.
The maps $x\mapsto W$ and $t\mapsto V$ both have degree $2\ell$.
Taking degrees in $V=\Phi(W)$ therefore gives $\deg\Phi=d$.

At a point where $f$ is finite and nonzero, the equation $f'(x)=0$
reduces to $bAB+\ell u(A'B-AB')=0$, with derivatives of $A$ and $B$
taken with respect to $u$. Divide by $u^2$ and complete the square to
obtain
\[
 [bW-(b-\ell)a-b-\ell]^2=(a-1)^2\big((b-\ell)^2-bd/a\big).
\]
The two solutions are
$W_\pm=((b-\ell)a+b+\ell\pm(a-1)z)/b$.
Their images under $\Phi$ are $J(z)=\Phi(W_+)\in k(z)=k(\sigma)$
and $J(-z)=\Phi(W_-)$, since $\sigma\mapsto\sigma^{-1}$ interchanges
$W_+$ and $W_-$. To apply Lemma~\ref{lem:quadraticapprox}, we must
show that $J(z)\ne J(-z)$.
At $z=\infty$ we have $a=-bd/z^2+O(z^{-4})$. Of the two solutions
of $u+u^{-1}=W_+$, the one with a pole at $z=\infty$ has the expansion
$u=-z/b+(b+\ell)/b+O(z^{-1})$. Hence
\[
 A/u^2=1+O(z^{-3}),\qquad
 B=-\frac{2\ell}{b}\bigl(1-d/z+O(z^{-2})\bigr).
\]
Using $\xi=u^b(A/B)^\ell$ in $J=\xi+\xi^{-1}$ gives
\[
 J(z)=Cz^d\bigl(1-bd/z+O(z^{-2})\bigr),\qquad
 C=(-1/b)^d(-2\ell/b)^{-\ell}\ne0.
\]
If $d$ is odd, the coefficient of $z^d$ changes sign under $z\mapsto-z$.
If $d$ is even, the nonzero coefficient of $z^{d-1}$ changes sign.
Thus $J(z)\ne J(-z)$. The only possible branch values of the maps $x\mapsto W$ and
$t\mapsto V$ are $2,-2,\infty$. As elements of $k(z)$, $W_+$ and
$J$ are nonconstant and hence distinct from these values. Since $W_+$ is a simple root of the equation for $W$,
each $x_0$ lying over $W_+$ is a simple critical point of $f$.

Let $r$ run through the sufficiently large powers of $p$ congruent to $1$ modulo $\ell$.
By Lemma~\ref{lem:quadraticapprox}, there exists $V_r\in k(T)$
with a simple pole at $T=2$ such that $h(V_r)\le r/2+O(1)$ and
$v(V_r-J)=r+O(1)$ at $\sigma=0$.
We first work over $K_2=\bar k((T-2))$. Hensel's lemma, applied to
$V_r^{-1}\eta^2-\eta+V_r^{-1}$ at $\eta=0$, gives a solution of
$\eta+\eta^{-1}=V_r$ with a simple zero at $T=2$.
By Eisenstein's criterion, a root $t$ of $t^\ell=\eta$ is a uniformizer
of $K_2(t)$. The monic polynomial $x^b A-tB$ of degree $d$ is
Eisenstein at $t$. Indeed, $a$ is divisible by $t$, and the constant
term is $-t$. This polynomial is separable, since it is irreducible
and $p\nmid d$.

Choose $1\le j\le\ell$ with $bj\equiv1\pmod\ell$, and put
\[
 w=x^r/t^j=u^{(r-bj)/\ell}(A/B)^{-j},\qquad
 y=(\xi w+\xi^{-1})/(w+1).
\]
Replacing $u$ by $u^{-1}$ replaces both $w$ and $\xi$ by their
inverses and leaves $y$ fixed. Thus $y$ is a rational function of
$W$ over $k(T)$. For the value of $t$ just chosen, $y$ is an
invertible fractional linear transformation of $x^r$, since
$V_r\ne\pm2,\infty$. As $K_2(t,x)/K_2(t)$ is separable, $x^r$
generates this extension, and so does $y$. It follows that $y$ has
degree at least $d$ over $\bar k(T)$. On the other hand,
$y\in k(T,W)$ and $\Phi(W)=V_r$, so its degree over $k(T)$ is at
most $d$. Consequently its primitive polynomial $F(T,Y)$ over $k[T]$
is separable and absolutely irreducible of degree $d$ in $Y$.

To estimate $h(F)$, first regard $W$ as an indeterminate and write
$y=R(W)$. The fractional linear transformation from $x^r$ to $y$
and its inverse have coefficients of bounded degree in $x$, since
$t=f(x)$ is fixed. Hence $\deg_x y=r+O(1)$, and $\deg_x W=2\ell$
gives $\deg_W R=(r+O(1))/(2\ell)$. The degree of $R$ in $T$ is
bounded independently of $r$. Indeed, extending the coefficient
field $k(W)$ to $k(x)$ preserves the degree in $T$, and in the
expression for $y$ in terms of $x$ only $t=f(x)$ depends on $T$.
Clear denominators in $Y=R(W)$ and $\Phi(W)=V_r$. The resulting
polynomials have degrees $O(1)$ and at most $h(V_r)+O(1)$ in $T$,
respectively. Their resultant with respect to $W$ is divisible by $F$.
For polynomials $P,Q$, the determinant of the Sylvester matrix gives
$\deg_T\Res_W(P,Q)\le(\deg_W P)(\deg_T Q)+(\deg_W Q)(\deg_T P)$.
Here the degrees in $W$ are $(r+O(1))/(2\ell)$ and $d$, whence
\[
 h(F)\le\frac{r+O(1)}{2\ell}(h(V_r)+O(1))+O(1)
       \le\frac{r^2}{4\ell}+O(r).
\]

We now work at $\sigma=0$. Fix a critical point $x_0$ above $W_+$ and
put $t_0=f(x_0)$. Since $t\mapsto V=t^\ell+t^{-\ell}$ is unramified at
$t_0$, the equation $t_r^\ell+t_r^{-\ell}=V_r$ has a solution with
$v(t_r-t_0)=r+O(1)$ for all sufficiently large $r$. In the local
coordinate $Z=x-x_0$ we have $f(x)-t_0=cZ^2(1+O(Z))$, with
$c\ne0$. Since $p$ is odd, $1+O(Z)$ has an analytic square root
near zero. Thus $f(x)=t_r$ has two roots $x_1,x_2$ tending to $x_0$
with $v(x_1-x_2)=r/2+O(1)$.

For finite $a,b$, write $[a,b]=|a-b|/(\max(1,|a|)\max(1,|b|))$
for their chordal distance. Since $x_0$ is finite and independent
of $r$, we have $[x_1,x_2]=q^{-r/2+O(1)}$ and hence
$[x_1^r,x_2^r]=[x_1,x_2]^r=q^{-r^2/2+O(r)}$.
At $t=t_r$ the fractional linear transformation from $x^r$ to $y$
has matrix $M(t_r)$, where
$M(t)=\left(\begin{smallmatrix}t^\ell&t^{j-\ell}\\1&t^j\end{smallmatrix}\right)$.
Since $t_0\ne0,\infty$ and $t_0^{2\ell}\ne1$, the limit $M(t_0)$
is invertible. Thus $M(t_r)$ and its inverse have bounded entries.
The chordal distance between the two images is therefore
$q^{-r^2/2+O(r)}$. The two images are
roots of $F$. Indeed, the equation $\Phi(W)=V_r$ is irreducible
over $k(T)$ because $k(T,W)$ contains $k(T,y)$ of degree $d$.
Its roots therefore give conjugate values of $y$. Replacing $F$ by
its reciprocal if necessary, we may assume that both roots have absolute value at most one, whence
$s(F)\ge r^2/2-O(r)$. It follows from~\eqref{eq:bound} that $h(F)\gg r^2$.
Together with the upper bound for $h(F)$ this proves~\eqref{eq:uniform-even}.

For even $d$ it remains to consider odd $p$ dividing $d-1$, since
Theorem~\ref{thm:abs} covers the other cases. For $4\mid d$ take
$b=2$. For $d\equiv2\pmod4$ take $b=4$ if $p\ge5$ and $b=8$
if $p=3$. In the last case $d\ge10$. In each case $\ell=(d-b)/2$
is odd and $2\ell\equiv1-b\not\equiv0\pmod p$.
Substitution in~\eqref{eq:uniform-even} gives the bounds in
Theorem~\ref{thm:universal} for even $d$.

\section{The constant field}\label{sec:constants}
Let $x$ be a root of a separable irreducible polynomial $F$ of degree $d$.
The full constant field of $K(x)$ is $K(x)\cap\bar k=\mathbb F_{q^c}$ for
some divisor $c$ of $d$. We denote this field by $k_c$.
The polynomial $F$ is absolutely irreducible if and only if $c=1$.

\begin{theorem}\label{thm:constants}
If $c>1$, then
\[
 s(F)\le \frac{2d}{c^2}\,h(F).
\]
For each divisor $c>1$ of $d$ and each integer $N\ge1$, there is such
a polynomial of logarithmic height $cN$ for which equality holds.
Hence the separation exponent for irreducible polynomials of degree $d$
that factor over $\bar k(T)$ is $2d/\ell^2$, where $\ell$ is the least
prime divisor of $d$.
\end{theorem}
\begin{proof}
Write $r=d/c$. The minimal polynomial of $x$ over $k_c(T)$ has degree $r$
and remains irreducible over $\bar k(T)$. To see this, let $\alpha\in\bar k$.
The minimal polynomial of $\alpha$ over $K(x)$ has all its roots in
$\bar k$, so its coefficients belong to $K(x)\cap\bar k=k_c$.
Thus $[K(x,\alpha):K(x)]=[k_c(\alpha):k_c]$. By the tower law,
$x$ has degree $r$ over $k_c(\alpha)(T)$, and $\bar k(T)$ is the union
of these fields.

Up to a constant factor, $F$ is the product of $c$ absolutely irreducible
polynomials of degree $r$ in $k_c[T][X]$. Indeed, the Frobenius
automorphism of $k_c/k$ permutes the monic irreducible factors transitively,
since $F$ is irreducible over $K$. Their primitive representatives have the
same logarithmic height, which by multiplicativity of the Gauss norm is
$h(F)/c$. For distinct roots $u_1,u_2$ of the same factor, inequality~\eqref{eq:bound} gives
$v(u_1-u_2)\le(r-1)h(F)/c$. If $u_1,u_2$ are roots of two different factors,
\eqref{eq:res} gives $v(u_1-u_2)\le 2rh(F)/c$. This proves the upper bound.

To obtain equality, we adapt a construction of Bugeaud and
Mignotte~\cite[(3.1)]{BugeaudMignotte2004} for integer polynomials.
Choose $\gamma\in k_c$ of degree $c$ over $k$, put $a=T^N$, and set
\[
 G_\eta(X)=X^r+(1+\eta X^{r-1})(1-aX),\qquad
 F_N=\prod_{i=0}^{c-1}G_{\gamma^{q^i}}.
\]
For each conjugate $\eta$ of $\gamma$, write $G_\eta=A-T^NB$, where
$B=X(1+\eta X^{r-1})$ and $A=X^r+1+\eta X^{r-1}$.
The polynomial $B$ has a simple zero at $0$, whereas $A(0)\ne0$.
This also holds for $r=1$, since $\eta\notin k$. At each nonzero
root of $B$ we have $A=X^r\ne0$. Hence $A$ and $B$ are coprime,
and Eisenstein's criterion at $X$ shows that $AZ^N-B$ is irreducible
in $\bar k[X,Z]$. Replacing $Z$ by $1/T$ and clearing denominators
shows that $G_\eta$ is absolutely irreducible. For distinct conjugates
$\eta,\theta$, the difference $G_\theta-G_\eta=(\theta-\eta)X^{r-1}(1-aX)$
is nonzero, while $G_\eta(1/a)=G_\theta(1/a)=a^{-r}$. Thus no two
factors are scalar multiples of one another. Frobenius permutes the $c$
factors transitively, so $F_N$ is irreducible over $K$.
Each factor has logarithmic height $N$, whence $h(F_N)=cN$.

For $\eta\ne\theta$, the formula for $G_\theta-G_\eta$, together with
$a^rG_\eta(1/a)=1$ and, for $r>1$, $G_\eta(0)=1$, gives
$\Res_X(G_\eta,G_\theta)=(\theta-\eta)^r$.
To find the distance between the closest roots, reduce $a^{-1}G_\eta$
modulo $T^{-1}$. Its reduction $-X(1+\eta X^{r-1})$ has degree $r$
and a simple root at $0$. In particular, the leading coefficient of
$G_\eta$ has absolute value $|a|$, and all its roots have absolute
value at most one. By Hensel's lemma it has a unique root $x_\eta$
with $|x_\eta|<1$. This root is simple, so $G_\eta$ is separable.
The $c$ absolutely irreducible factors of $F_N$ therefore show, by
the first part of the proof, that the full constant field is $k_c$.

For $\eta\ne\theta$, the only common root of the two reductions is $0$.
It follows that $|u-v|=1$ for every pair of roots $u$ of $G_\eta$ and
$v$ of $G_\theta$, except for $(x_\eta,x_\theta)$.
Taking absolute values in the product formula for the resultant gives
$1=|a|^{2r}|x_\eta-x_\theta|$. Thus $s(F_N)=2rN$.
\end{proof}

We can now compare the two exponents $E_{q,\mathrm{irr}}(d)$ and
$E_{q,\mathrm{abs}}(d)$. For $c>1$ the preceding theorem gives an
exponent at most $d/2$. By Theorem~\ref{thm:universal},
$E_{q,\mathrm{abs}}(d)\ge d-8\ge d/2$ for $d\ge16$, and
$E_{q,\mathrm{abs}}(d)\ge d-2\ge d/2$ for $d\ge4$ odd or divisible
by four. For the remaining degrees $2,3,6,10,14$, the integer $d-1$
is either $1$ or a prime power, so Theorem~\ref{thm:abs} gives
$E_{q,\mathrm{abs}}(d)=d-1$. Hence
$E_{q,\mathrm{irr}}(d)=E_{q,\mathrm{abs}}(d)$ for every $q$ and $d$.

\section{When the loss is bounded}\label{sec:loss}

\begin{theorem}\label{thm:loss}
Let $k=\mathbb F_q$ have characteristic $p$, and let $n\ge1$. There are
reducible polynomials of degree $n+1$ with unbounded height and bounded
$\Delta$ if and only if $n$ satisfies at least one of the following
conditions. In the list, $P$ denotes a positive power of $p$.
\begin{enumerate}
\item $p\nmid n$.
\item $n=Pm$ for some $m\mid P-1$.
\item $p=2$ and $n\equiv2\pmod4$.
\item $n=P(P^2-1)$ or $n=P(P^2-1)/\gcd(2,P-1)$.
\item $p=3$ and $n=60$.
\end{enumerate}
In each case the polynomials can be taken to be products of a linear
factor and a fixed absolutely irreducible factor of degree $n$.
For every other $n$ there is a constant $c_n>0$ such that
$\Delta(F)\ge c_n\sqrt{h(F)}$ for every reducible $F$ of degree $n+1$
and sufficiently large logarithmic height.
\end{theorem}

Theorem~\ref{thm:red} covers $p\nmid n$, so we may assume that $p\mid n$.
Suppose that $W$ is reducible of degree $n+1$ and that
$s(W)>(n-1)h(W)$. By~\eqref{eq:lossres}, a closest pair consists of
a root $\alpha$ of an irreducible factor $F$ of degree $n$ and the
root $u=a/b$ of the remaining linear factor. Put $B=h(F)$ and
$r=b^nF(a/b)$. Then
\begin{equation}\label{eq:lossclass}
 h(W)=B+h(u),\qquad (n-1)B+\deg r\le\Delta(W).
\end{equation}
Each conjugate of $\alpha$ over $K_\infty$ is just as close to $u$.
Two distinct conjugates would therefore violate~\eqref{eq:bound} for
$F$, since $s(W)>(n-1)B$. Thus $\alpha\in K_\infty$. The monic
irreducible factor of $F$ over $\bar k(T)$ having root $\alpha$ is
fixed by the automorphism that raises the constants to their $q$th
powers and fixes $T$, since it fixes the Laurent series $\alpha$. It follows that $F$ is absolutely
irreducible.

Suppose that $n\ge4$ and that the cross-ratio of any four distinct roots of $F$ lies in
$\bar k$. A fractional linear transformation $M$ sending three roots
to $0,1,\infty$ then takes every root to a point of
$\mathbb P^1(\bar k)$. For every automorphism $\tau$ of the splitting
field over $\bar k(T)$, the transformation $M\tau(M)^{-1}$ permutes
these $n$ points. Its coefficients can be taken in $\bar k$, since
the images of three points determine it. These transformations form
a finite group, because they induce the permutations $M(x)\mapsto M(\tau x)$
on these points. The action is transitive by absolute irreducibility. Thus $n$ is the size of an orbit of a finite
subgroup of $\mathrm{PGL}_2(\bar k)$.

\subsection{The possible orbit sizes}
We determine the orbit sizes divisible by $p$, using the classical
count of fixed points of fractional linear transformations
(see Faber~\cite[Sections~5--6]{Faber}). Let $G$ be a finite
subgroup of $\mathrm{PGL}_2(\bar k)$ of order $g$ divisible by $p$.
Let $P$ be the order of a Sylow $p$-subgroup and $a$ the number of such
subgroups. A nonidentity projectivity has two fixed points, except
when it has order $p$, in which case it has one. A Sylow $p$-subgroup
fixes the unique fixed point of any central element of order $p$.
Sending this point to infinity identifies the subgroup with a group of
translations. The translations in the full stabilizer form its unique
Sylow $p$-subgroup. Thus the $a$ fixed points of the Sylow subgroups
are distinct and form one orbit. A Sylow subgroup acts freely on the
other $a-1$ points, so $a=1+tP$ for some $t\ge0$. Its fixed point
has stabilizer of order $Pm$, where $m\mid P-1$, since each nonidentity multiplier permutes the $P-1$ nonzero translation
parameters without fixing any of them. In
particular $g=aPm$.

An orbit of size $b$ accounts for $g-b$ pairs $(x,\gamma)$ with
$1\ne\gamma\in G$ and $\gamma x=x$. There are $a(P-1)$ elements of
order $p$. After subtracting the $g-a$ pairs from the orbit of the
Sylow fixed points, the number of pairs left is
\[
 2g-2-a(P-1)-(g-a)=g-2-a(P-2).
\]
Each further orbit of size less than $g$ accounts for at least $g/2$
pairs. There is consequently at most one such orbit, and its size,
if it exists, is $b=2+a(P-2)$. For $t=0$ the only possible sizes
are $1,P,g$. For $t>0$ the remaining count is at least $2a-2>0$.
Since $b=P(1+t(P-2))$ divides $g$, we have
\[
 1+t(P-2)\mid (1+tP)m.
\]
The two factors $1+t(P-2)$ and $1+tP$ have greatest common divisor
dividing $2$. Hence $1+t(P-2)\le2m\le2(P-1)$. For $P\ge3$ this
leaves $t=1,2$ and the additional possibility $P=t=3$. For $t=2$
the greatest common divisor is one, whereas $2P-3>m$. For $t=1$ we
get $m=P-1$ or, for odd $P$, $m=(P-1)/2$. The possible sizes divisible
by $p$ are then $g$ and $P(P-1)$. If $P=t=3$, then $m=2$, $g=60$
and $b=12=|\mathrm{PSL}_2(\mathbb F_3)|$. Finally, $P=2$ gives
$m=1$, $g=2(1+2t)$ and $b=2$. This gives all the possibilities in
Theorem~\ref{thm:loss}.

Each size on the list occurs as the order of a group stable under the
$q$th-power map on coefficients. For $p\nmid n$, take the rotations
$z\mapsto uz$ with $u^n=1$. For $n=Pm$ take the maps $z\mapsto uz+v$
with $u^m=1$ and $v\in\mathbb F_P$. For $p=2$ and $n\equiv2\pmod4$
take the maps $z\mapsto uz$ with $u^{n/2}=1$ together with
$z\mapsto 1/z$. The
two orders $P(P^2-1)$ and $P(P^2-1)/\gcd(2,P-1)$ are those of
$\mathrm{PGL}_2(\mathbb F_P)$ and $\mathrm{PSL}_2(\mathbb F_P)$.

For $p=3$ and $n=60$ there is a small explicit example. Take
$\eta^2=\eta+1$ in $\mathbb F_9$. Label $\infty$ by the pair $45$
and the nine finite points by the pairs in the table.
\[
\begin{array}{c|ccc}
 &z&z+1&z+2\\ \hline
z=0&12&23&13\\
z=\eta&25&35&15\\
z=-\eta&14&24&34
\end{array}
\]
On these labels $z\mapsto z+1$, $z\mapsto\eta^2/z$ and $z\mapsto z^3$
act as $(123)$, $(14)(25)$ and $(45)$, respectively. The first two
generate $A_5$. Indeed, their product has order five, so the subgroup
they generate has order divisible by $30$, and $A_5$ has no subgroup
of index two since it is generated by $3$-cycles. The cubing map
therefore normalizes the group of sixty projectivities.

\subsection{Examples with a fixed factor}
For each $n$ on the list with $p\mid n$, take one of the groups $G$
of order $n$ constructed above. The coefficients of $\prod_{\gamma\in G}(Y-\gamma(z))$
lie in $k(z)$ and generate a field $k(J)$ by L\"uroth's theorem.
The polynomial gives $\deg_z J\le n$, while the $n$ automorphisms
over $\bar k(J)$ give the reverse inequality. The fibers of $J$ are
the $G$-orbits. The fixed-point count shows that at most two of them
have fewer than $n$ points. Thus some point of $\mathbb P^1(k)$ has
a fiber $\Omega$ of size $n$, even for $q=2$. Changing the coordinate
on the target over $k$, take $T$ with pole at this fiber. It has
degree $n$ in $z$ and a simple pole at each point of $\Omega$.

Choose a power $Q$ of $q$ for which the points of $\Omega$ and the
matrices of $G$ are defined over $\mathbb F_Q$. The transformation
\[
 M_z(X)=\frac{(X-z^Q)(z^{Q^2}-z)}{(X-z)(z^{Q^2}-z^Q)}
\]
sends $z,z^Q,z^{Q^2}$ to $\infty,0,1$. Hence
$M_{\gamma z}(\gamma X)=M_z(X)$ for $\gamma\in G$. Fix a finite
$c\in\Omega$ and put $\alpha=M_z(c)$. Its conjugates over $\bar k(T)$
are the $n$ distinct values $M_z(c')$, $c'\in\Omega$. Since the
$q$th-power map on the constants permutes $\Omega$, their monic
polynomial lies in $k(T)[X]$. Let $F\in k[T][X]$ be its primitive
representative.

For $R=Q^j$, $j\ge3$, the function $u=M_z(z^R)$ is invariant under
$G$ and belongs to $k(z)$, so $u\in k(T)$. Its expression gives
$nh(u)=\deg_z u\le R+Q^2$. At $z=c$ the difference
\[
 u-\alpha=
 \frac{(z^{Q^2}-z)(z^Q-z)(z^R-c)}
 {(z^{Q^2}-z^Q)(z^R-z)(c-z)}
\]
has order $R-Q$. Since $T$ has a simple pole there, $v(u-\alpha)=R-Q$.
The limit $\alpha$ therefore belongs to $K_\infty$ by completeness.
The heights $h(u)$ are unbounded because $\alpha$ has degree $n>1$. Multiplying $F$ by the primitive linear
polynomial with root $u$ gives polynomials of unbounded height with
$\Delta\le nh(F)+Q^2+Q$.

For example, $n=6$ occurs on the list in characteristics two and three.
In both cases the Laurent series $\alpha$ has degree six and irrationality
exponent six. Indeed, $v(\alpha-u)\ge6h(u)-O(1)$, and Liouville's
inequality gives the reverse bound for the exponent. Bugeaud singled out
these two cases in his discussion of a question of Mahler
\cite[Problem~1.1 and p.~193]{Bugeaud2022}.

\subsection{A lower bound outside the list}
If $n$ lies outside the list, then $n\ge4$. The argument at the
beginning of this section shows that whenever $s(W)>(n-1)h(W)$,
four roots of $F$ in~\eqref{eq:lossclass} have a nonconstant
cross-ratio. For a fixed algebraic Laurent series, Voloch related
rational approximation to the cross-ratios of its conjugates
\cite{Voloch,LdM}. Here we need an estimate uniform in the factor $F$.

\begin{lemma}\label{lem:lossfour}
Let $F\in k[T][X]$ be separable of degree $n\ge4$, and suppose that
four of its roots have a cross-ratio outside $\bar k$. Put $B=h(F)$.
For coprime $a,b\in k[T]$ with $b\ne0$ and $r=b^nF(a/b)\ne0$, we have
\[
 h(a/b)\ll_n (B+1)(B+1+\deg r).
\]
\end{lemma}
\begin{proof}
Let $L$ be the field generated by the four roots $x_1,\ldots,x_4$
over $\bar k(T)$ and put $D=[L:\bar k(T)]\le n^4$. For $x\in L$
write $h_L(x)$ for the degree of its pole divisor. Each $x_i$
satisfies $h_L(x_i)\le DB$. Indeed, if $f_n$ is the leading
coefficient of $F$, the homogeneous coordinates $[f_nx_i:f_n]$ are
integral at every finite place. At a place of ramification index $e$
above infinity, each coordinate has pole order at most $eB$. For
$f_nx_i$ this follows from its monic equation, whose coefficient in
degree $n-j$ has degree at most $jB$ in $T$.

The genus $g$ of $L$ satisfies $g\ll_n B+1$. To see this, choose
a linear combination $z$ of the $x_i$ over $\bar k$ that separates
the $D$ embeddings of $L$ over $\bar k(T)$. Then $L=\bar k(T,z)$
and $h_L(z)\le4DB$. For every $l\ge0$ the $D(l+1)$ functions
$T^iz^j$ with $0\le i\le l$ and $0\le j<D$ are linearly independent.
Their pole divisors are bounded by $l(T)_\infty+(D-1)(z)_\infty$.
For sufficiently large $l$, the Riemann--Roch formula gives
$D(l+1)\le lD+(D-1)h_L(z)+1-g$, as required
\cite[Theorem~1.5.17]{Stichtenoth}.

Let $M$ send $x_1,x_2,x_3$ to $0,\infty,1$ and put
$\gamma=M(x_4)\notin\bar k$. Write $u=a/b$. Both $M(u)$ and
$M(u)/\gamma$ are finite and nonzero. Let $Q$ be the largest power
of $p$ for which they are both $Q$th powers in $L$. Their quotient
$\gamma$ is also a $Q$th power, so $Q\le h_L(\gamma)$. Every
constant in $\bar k$ is a $p^j$th power for every $j\ge1$. Thus one of the two values has the form
$V^Q$ with $V\notin L^p$. The cross-ratio formula
\[
 M(X)=\frac{(X-x_1)(x_3-x_2)}{(X-x_2)(x_3-x_1)}
\]
gives $h_L(\gamma)\ll_n B$ and
$D h(u)=h_L(u)\le Qh_L(V)+O_n(B)$. For the latter bound apply the
inverse of $M$ or $M/\gamma$ to $V^Q$. Its matrix entries, up to a
common scalar, are polynomials of bounded degree in the four roots,
so applying the matrix in homogeneous coordinates increases the height
by at most $O_n(B)$.

Let $S$ be the places of $L$ above infinity and above the zeros of
$f_n\Disc(F)r$. Then $|S|\ll_n 1+B+\deg r$. Outside $S$ the four
roots have distinct finite reductions, and $[a:b]$ reduces to none
of them. Both transformations $M$ and $M/\gamma$ take three of the
four reduced roots to $0,1,\infty$, so all places above these three
values of $V$ lie in $S$. The map defined by $V$ is separable, since
$V\notin L^p$. Put $m=h_L(V)$. At a point of ramification index $e$
the different exponent is at least $e-1$. The three fibers thus
contribute at least $3m-|S|$ to the degree of the different, which
is $2g-2+2m$ by the Riemann--Hurwitz formula
\cite[Theorem~3.4.13]{Stichtenoth}. Hence $h_L(V)\le 2g-2+|S|$.
The bounds for $Q$ and $g$ give the assertion.
\end{proof}

We now finish the proof of Theorem~\ref{thm:loss}. If
$s(W)\le(n-1)h(W)$, then $\Delta(W)\ge h(W)$. Otherwise,
Lemma~\ref{lem:lossfour} and~\eqref{eq:lossclass} give
\[
 h(W)=B+h(a/b)\ll_n(1+\Delta(W))^2.
\]
Thus $\Delta(W)\gg_n\sqrt{h(W)}$ for every sufficiently large
$h(W)$. The families in Theorem~\ref{thm:red} attain this order.

\medskip
{\small\raggedright
\noindent\textbf{Funding.}\enspace T.~P. acknowledges support from the Croatian Science Foundation
under project IP-2022-10-5008 (TEBAG). He also acknowledges support from
the project “Implementation of cutting-edge research and its application
as part of the Scientific Center of Excellence for Quantum and Complex
Systems, and Representations of Lie Algebras” (Grant No.~PK.1.1.10.0004),
co-financed by the European Union through the European Regional Development
Fund under the Competitiveness and Cohesion Programme 2021–2027. This
research was funded by the European Union through NextGenerationEU under
the National Recovery and Resilience Plan 2021–2026 (institutional grant
of the Faculty of Science, University of Zagreb, IK IA 1.1.3. Impact4Math).\par}

\end{document}